\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=153mm,height=238mm,hcentering,headheight=14pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{25,65,98}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\hypersetup{
  pdftitle={Hadwiger's conjecture on the Wills functional},
  pdfauthor={Wren Aquila},
  pdfsubject={Lattice points, successive cuts and totally separable packings},
  pdfkeywords={Wills's 1973 conjecture, Hadwiger, Ehrhart, intrinsic volumes, lattice points, separable packings}
}
\pdftrailerid{}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\W}{\mathcal W}
\newcommand{\dt}{\,dt}
\newcommand{\du}{\,du}
\newcommand{\ds}{\,d\sigma}
\newcommand{\half}{\tfrac12}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\proj}{proj}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Hadwiger's conjecture on the Wills functional\par}
  \vspace{5pt}
  {\large Lattice points, successive cuts and totally separable packings\par}
  \vspace{15pt}
  {\large\scshape Wren Aquila\par}
  \vspace{4pt}
  December 2026
\end{center}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
Hadwiger conjectured in 1975 that the Wills functional is superadditive
under taking the convex hull of two compact convex sets at distance
at least one. We prove that this holds exactly for $d\le23$. Thin
versions of Betke's cone give counterexamples for $d\ge24$.
We deduce Wills's 1973 lattice point bound for $4\le d\le23$, with
equality precisely for integral coordinate boxes. We recover Ehrhart's
box bound, proved in every dimension by Adri\'an V\'azquez Velasco.
For $4\le d\le23$ we also answer
Problem~7 of Bezdek and L\'angi on successive cuts and prove Bezdek's
cube conjecture for totally separable ball packings, giving the sharp
density $\kappa_d/2^d$. Ehrhart's bound and all results through
dimension four have computer-free proofs. A finite calculation extends
the argument through dimension 23 and gives 23 leading intrinsic
volumes with coefficient one in arbitrary dimension.
\end{abstract}

\section{Main results}\label{sec:results}

Write $G(K)=\#(K\cap\Z^d)$ and $\W(K)=\sum_{j=0}^d V_j(K)$, where the
$V_j$ are the intrinsic volumes, $V_0=1$ and $V_d=\vol_d$. Throughout,
a body is a nonempty compact convex set, possibly of lower dimension.
A point has Wills functional one. We join the lattice points in stages,
retaining at least the sum of the two functionals at each step.

Hadwiger \cite[p.~219, (2.7)]{H75} proposed this route to Wills's
bound, called the following inequality the key relation and could
not prove it. Betke \cite[p.~208]{B77} disproved it in all sufficiently
large dimensions using a unit ball in a hyperplane and a point one
unit above its centre. Betke gave no numerical threshold.

\begin{theorem}[Hadwiger's conjecture]\label{thm:h}
The inequality
\begin{equation}\label{eq:h}
   \W\big(\conv(E\cup F)\big)\ge \W(E)+\W(F)
\end{equation}
holds for every pair of bodies $E,F\subset\R^d$ with
$\dist(E,F)\ge1$ if and only if $d\le23$. In this range choose any orthonormal
coordinates and origin for which $E$ lies at heights $t\le0$ and $F$
at heights $t\ge1$. Equality holds exactly when the parts of the hull
at $t\le0$ and $t\ge1$ are $E$ and $F$, respectively, and its part
in $0\le t\le1$ is a right prism $A\times[0,1]$. In particular the
distance is then one.
\end{theorem}

We vary the base radius $s$ of Betke's cone, keeping height one.
For $m=d-1\ge1$ the difference in \eqref{eq:h} is
$c_m s^2+O_m(s^3)$ as $s\downarrow0$, where
\begin{equation}\label{eq:cutoff}
 c_m=\frac m2-\frac{\pi(m-1)}6,\qquad
 c_m>0\ \Longleftrightarrow\ m<\frac{\pi}{\pi-3}=22.1875399\ldots .
\end{equation}
The last admissible dimension is $1+\lfloor\pi/(\pi-3)\rfloor=23$.
The margins on either side are
\[
 c_{22}=11-\frac{7\pi}{2}=0.0044257124\ldots,\qquad
 c_{23}=\frac{23}2-\frac{11\pi}3=-0.0191730631\ldots .
\]

\subsection{Lattice points}
An \emph{integral box} is a product of closed coordinate intervals with
integer endpoints. We allow zero lengths.

\begin{corollary}[Wills's lattice point bound]\label{cor:w}
For every body $K\subset\R^d$ with $1\le d\le23$,
\begin{equation}\label{eq:w}
                  G(K)\le \W(K).
\end{equation}
Equality holds exactly for integral boxes.
\end{corollary}

This is the upper inequality in Wills's 1973 paper
\cite[p.~60, (6)]{W73}. Wills later dated the conjecture to 1971
\cite[p.~509]{W78}. Overhagen \cite[pp.~217--218]{O} records the
equality clause as part of the conjecture and credits Nosarzewska
\cite{N} with the planar estimate. Ehrhart \cite[pp.~138--140,
Theorem~2]{E} distinguishes the interior count from the count
including the boundary and proves the latter bound with equality
only for integral rectangles parallel to the axes. Overhagen proves
the three-dimensional result with equality. Hadwiger credits Betke
and Overhagen jointly \cite[p.~220, note~3]{H75}.

Betke \cite[p.~208]{B77} credits Hadwiger and Wills \cite{HW} with
low-dimensional special cases of \eqref{eq:h}. For \eqref{eq:w},
Wills \cite[p.~509]{W78} reports earlier three-dimensional special
cases \cite{HW73} and a class of bodies of revolution \cite{HW}
through dimension six, numerically through dimension 20. Kampf
\cite[p.~32]{Kampf} also records products of such bodies. Both
$G$ and $\W$ multiply on products in disjoint coordinate blocks.
For lattice zonotopes in every dimension see Hadwiger \cite[p.~272]{H79} and
Betke and Gritzmann \cite{BG}. Gritzmann and Wills \cite{GW} give a
general upper estimate with other coefficients.

Hadwiger \cite[pp.~271--272]{H79} gives simplex counterexamples
to \eqref{eq:w} for $d\ge441$. Betke and Henk \cite[\S\S1, 3]{BH}
give counterexamples for every $d\ge207$, starting with $14$ times
the coordinate crosspolytope in dimension 207. Henk had announced
this example in \cite[p.~7]{H91}. To our knowledge the exact range in
Theorem~\ref{thm:h} and the general proof of \eqref{eq:w} for
$4\le d\le23$ are new. The obstruction to \eqref{eq:h} leaves
\eqref{eq:w} undecided for $24\le d\le206$.

Wills's 1981 conjecture concerns a different comparison. For an
origin-symmetric lattice polytope $P\subset\R^d$ with the origin as
its only interior lattice point, it asks whether each coefficient of
the Ehrhart polynomial $G(tP)$ for integers $t\ge0$ is at most the
corresponding coefficient of $(2t+1)^d$, the polynomial of $[-1,1]^d$. Goel
\cite[Conjecture~1.1 and Corollary~1.4]{Goel} reports that this
coefficient bound holds in general exactly for $d\le4$.

\subsection{The projection bound and Ehrhart's box conjecture}
Adri\'an V\'azquez Velasco \cite[(1)--(2)]{V203} proved Ehrhart's box
conjecture in every dimension by sharpening Davenport's projection
estimate. We ask how many successive projection sums one can replace
by intrinsic volumes.

Let $P_I$ denote orthogonal projection onto the coordinates indexed by
$I\subseteq\{1,\ldots,d\}$. Put
\[
 A_j(K)=\sum_{|I|=j}\vol_j(P_I K),\qquad
 T_r^d(K)=\sum_{k=0}^{\min(r,d)} V_{d-k}(K).
\]
We take $A_0=1$, empty sums to be zero and out-of-range intrinsic
volumes to be zero.

\begin{theorem}[Projection bound]\label{thm:p}
For every body $K\subset\R^d$ and every integer $0\le r\le22$,
\begin{equation}\label{eq:p}
           G(K)\le T_r^d(K)+\sum_{j=0}^{d-r-1} A_j(K).
\end{equation}
For each $r$, equality holds exactly for integral boxes.
The cases $r=0,1,2$ have computer-free proofs in all dimensions.
\end{theorem}

At $r=0$ this is the upper half of Davenport's projection estimate
\cite[Theorem]{D}, with one interval per nonempty fibre, also in
every coordinate projection. Henze's more general parallelepiped
inequality \cite[Lemmas~1.1 and~2.1]{Henze} gives the equality
case for full-dimensional bodies. Each further step replaces a
projection sum by an intrinsic volume. We will show that
\begin{equation}\label{eq:compare}
          V_j(K)\le A_j(K)\le\binom dj V_j(K).
\end{equation}
Henk \cite[p.~7]{H91} asked which weights in an upper bound
$G(K)\le\sum_j \rho_j V_j(K)$, $\rho_j\ge1$, can be set equal to
one. Taking $r=22$ allows all 23 leading weights to be one whenever
$d\ge22$, with $\rho_j=\binom dj$ for $j\le d-23$.

The case $r=1$ implies Ehrhart's box bound. V\'azquez Velasco
\cite[(1), (6)]{V203} already obtained a stronger form of \eqref{eq:p}
at this order, replacing $V_{d-1}(K)$ by the mean diagonal projection term
\[
 \Phi_d(K)=\sqrt d\,\mathbb E_\xi
 \vol_{d-1}(\proj_{\xi^\perp}K)\le V_{d-1}(K),
\]
where $\xi$ is uniform on $\{-1,1\}^d$. Corollary~(2) of \cite{V203}
gives the following inequality for any enclosing coordinate box.
V\'azquez Velasco also proves the equality case for full-dimensional
$K$ and the smallest integral box. Theorem~\ref{thm:p} treats higher orders
through $22$ and includes degenerate sets in the equality statement.

\begin{corollary}[Ehrhart's box bound]\label{cor:e}
Let $K\subset\R^d$ be a body, $d\ge2$, and let $Q$ be any coordinate
box containing $K$. Then
\begin{equation}\label{eq:box}
 G(K)\le V_d(K)+V_{d-1}(K)+\sum_{j=0}^{d-2} V_j(Q).
\end{equation}
For either the smallest coordinate box or the smallest integral box,
equality holds exactly when $K$ is itself an integral box.
\end{corollary}
\begin{proof}
The volumes of the coordinate projections of a box are the products
of the corresponding side lengths. Their sum in degree $j$ is $V_j(Q)$,
as follows also from \eqref{eq:product} below. Thus
$A_j(K)\le A_j(Q)=V_j(Q)$. Use Theorem~\ref{thm:p} with $r=1$,
including its equality statement.
\end{proof}

In 1964 Ehrhart conjectured in dimension three that
$G(K)\le V_3(K)+V_2(K)+a+b+c+1$, where $a,b,c$ are the actual
coordinate widths, with equality only for integral boxes
\cite[p.~145, (6)]{E}. This is exactly \eqref{eq:p} at $d=3$, $r=1$.
Henk's dissertation \cite[p.~7]{H91} states \eqref{eq:box} for the
smallest axis-parallel box, citing Ehrhart's 1977 book \cite{E77}.
In a 2004 report Henk \cite[p.~2089]{Henk} uses the smallest lattice
box and credits Ehrhart with the proof through dimension three and
the conjecture in all dimensions.

As universal inequalities the two box formulations are equivalent.
Indeed, if $G(K)>0$, apply the lattice-box version to
$L=\conv(K\cap\Z^d)$. Then $G(L)=G(K)$, the tight box of $L$ is
integral and lies in the tight box of $K$, and the two leading
volumes are monotone. The gain from actual projections in
\eqref{eq:p} at $r=1$ first occurs in dimension four.

Henk also asks whether the first two intrinsic volumes can be kept
with coefficient one, allowing a dimension-dependent constant on
the rest. Equivalently, for $d\ge2$ is the following supremum finite?
\[
 C_d^*=\sup_K\frac{G(K)-V_d(K)-V_{d-1}(K)}{\sum_{j=0}^{d-2} V_j(K)} .
\]
Henk \cite[p.~7]{H91} reports an unpublished result with Betke for
coefficient $1+\varepsilon$ on $V_{d-1}$ and a constant depending on
$d,\varepsilon$. Henriksson \cite[Theorem~1.1, \S\S5.4, 6.4]{Hen}
proves finiteness with explicit recursive constants and asks about
the optimum and its maximizers in low dimensions. Both Henriksson's
proof and ours slice at integer heights. V\'azquez Velasco \cite[(3)]{V203}
gives the binomial coefficients for the remaining terms. The companion
note \cite[(1)]{Vdis} gives a two-sided discrepancy estimate.
Corollary~\ref{cor:w} gives $C_d^*=1$ for
$2\le d\le23$, with precisely the integral boxes as maximizers.
For higher dimensions, use \eqref{eq:p} at $r=22$ and
\eqref{eq:compare} to obtain
\[
 C_d^*\le\max_{0\le j\le d-23}\binom dj\qquad(d\ge24).
\]
For $24\le d\le44$ this improves the bound
$\max_{0\le j\le d-2}\binom dj$ of \cite[(3)]{V203}, which also follows
from $r=1$. In particular $C_{24}^*\le24$.

\subsection{Successive cuts and packings}
A successive hyperplane cut divides one current cell into two. A packing
is \emph{totally separable} if each pair of balls admits a separating
hyperplane missing the interiors of all the balls.

\begin{theorem}[Successive cuts]\label{thm:cuts}
Let $1\le d\le23$. Suppose $N-1$ successive cuts of a body $Q$
produce $N$ cells, each containing a closed ball of radius $R>0$.
In units of $2R$, the convex hull $K$ of the chosen centres
satisfies $N\le\W(K)$. If $Q$ is a rectangular box, then
\begin{equation}\label{eq:cuts}
                  \vol_d(Q)\ge N(2R)^d.
\end{equation}
At equality in \eqref{eq:cuts} the side lengths $L_i$ in units of
$2R$ are integers and the centres, measured from a corner along
the edges in the same units, form the grid
$\prod_{i=1}^d\{1/2,3/2,\ldots,L_i-1/2\}$. This grid realizes equality.
\end{theorem}

\begin{corollary}[Totally separable packings]\label{cor:density}
Let $1\le d\le23$. For a totally separable packing of $N$ balls
of diameter one, let $K$ be the convex hull of their centres. Then
$N\le\W(K)$. If such a packing, scaled to radius $R>0$, lies in a
rectangular box $Q$, then \eqref{eq:cuts} holds with the same equality
case. The maximum upper
density of a totally separable packing of congruent balls is
$\kappa_d/2^d$, where $\kappa_d$ is the volume of the unit ball.
The cubic packing attains it.
\end{corollary}

For cubes in $4\le d\le23$, Theorem~\ref{thm:cuts} answers Problem~7
of Bezdek and L\'angi \cite[pp.~19--20]{BL}, and
Corollary~\ref{cor:density} proves Bezdek's Conjecture~1 \cite{B21}.
In the plane G.~Fejes T\'oth and L.~Fejes T\'oth proved the finite
packing bound for every convex quadrilateral and the density bound
\cite[Theorem~3.1 and Corollary~3.2]{BL}. In dimension three, Bezdek and L\'angi
\cite[p.~19]{BL} credit Kert\'esz \cite{K} with the cube packing
bound and deduce the successive-cut bound from Kert\'esz's method. Their
Theorem~3.13 also bounds the sum of the surface areas of the cells.
In dimension 24 the sharp cut and density questions remain undecided
here. Section~\ref{sec:near} gives bounds within a factor $1.00007$
for both problems and for Wills's lattice point bound.

\subsection{Where the computation enters}
Sections~\ref{sec:split}--\ref{sec:scalar} reduce \eqref{eq:h} to a
slab of height one. An exact section formula measures the cost of
moving its supporting planes. Integrating by parts on the sphere
leaves one scalar differential inequality at a time, in order of
decreasing intrinsic degree.

Section~\ref{sec:hand} solves these inequalities by hand through
dimension four. The cone obstruction in Section~\ref{sec:cone} is
analytic. Section~\ref{sec:projection} stops after $r$ steps and
recovers the last term by projection. Ehrhart's bound needs just
the first scalar inequality.

For Theorems~\ref{thm:h} and~\ref{thm:cuts} and
Corollaries~\ref{cor:w} and~\ref{cor:density}, the proof uses
Appendix~\ref{sec:cert} exactly in dimensions $5\le d\le23$.
For Theorem~\ref{thm:p} the construction uses that appendix for
$r\ge3$, with the cases $d\le4$ already covered by hand.
The dimension-24 estimates and the numerical comparison of fixed
cone radii also use the appendix.

\subsection{Formalization}
The following statements have been formally verified in Lean~4 with
Mathlib. In the formalization a body is a nonempty compact convex
subset of $\R^d$, possibly lower-dimensional, $\W$ is defined by the
integral~\eqref{eq:gaussian} and $V_j$ by the coefficients of Steiner's
formula in the normalization of Section~2.1. It is proved that
$\W=\sum_jV_j$ and that $V_j$ of a coordinate box is the elementary
symmetric function of its side lengths. Theorem~\ref{thm:h} is verified in every
dimension, with its equality case for every choice of coordinates as
stated there and the attainment of distance one at equality, and for
$d\ge24$ with full-dimensional counterexamples at distance greater than
one. Also verified are the expansion before~\eqref{eq:cutoff} of the
difference $\Delta$ in~\eqref{eq:h} for the cone of height one and base
radius $s$, in the form $|\Delta-c_ms^2|\le C_ms^3$ for $0\le s\le1$,
with $c_m>0$ exactly for $m\le22$, Corollary~\ref{cor:w},
Theorem~\ref{thm:p} with
inequality~\eqref{eq:compare} and Henk's weights $\rho_j=\binom dj$ for
$j\le d-r-1$, and Corollary~\ref{cor:e}, where moreover equality forces
an integral box for every enclosing coordinate box.
Theorem~\ref{thm:cuts} and Corollary~\ref{cor:density} are verified
with their box statements for boxes whose edges are parallel to the
coordinate axes and with the density statement for balls of diameter
one, the upper density being taken over closed balls centred at the
origin. Further verified are the value and the bounds for $C_d^*$ in
Section~1.2, the sausage inequality of Section~2.5 with its equality
case, and in dimension 24 the allowance $7/100007$, the failure of the
allowance $6.77\cdot10^{-5}$, the bounds with factor $1.00007$ in
Section~\ref{sec:near} and the first failures and the enclosure in
Appendix~\ref{sec:radii}. The results through dimension
four, inequality~\eqref{eq:compare}, the cases $r\le2$ of
Theorem~\ref{thm:p}, Corollary~\ref{cor:e}, the expansion
before~\eqref{eq:cutoff} and the failure for $d\ge24$ are proved
without the integer certificate. For the other positive results Lean's
kernel recomputes the rows of all 640 columns of Appendix~\ref{sec:cert} from
the parameters produced by the accompanying script, checks the
parameters $L,A$ of~\eqref{eq:data} against $\lambda_k$ and $\alpha_k$
by its own interval arithmetic and deduces~\eqref{eq:boundary},
\eqref{eq:step}, $M_{22}(s)>0$ and $M_{23}(s)\ge-7/100007$ for all
$s>0$. The cone values of Appendix~\ref{sec:radii} are verified by
rational interval enclosures instead.

The formal proofs of the positive results take a different route from
Sections~\ref{sec:identity}--\ref{sec:projection}. They use polytopes,
metric projections and Gaussian integrals at all scales in place of
smooth normal coordinates, so Lemmas~\ref{lem:identity}, \ref{lem:var},
\ref{lem:end} and~\ref{lem:sweep} and Propositions~\ref{prop:criterion}
and~\ref{prop:graded} are not verified as stated. Lemma~\ref{lem:slab}
and formula~\eqref{eq:cone} are. Not formalized are the consequences
for radii, mean width and diameter after Corollary~\ref{cor:w}, the
remark on bounded convex sets, the deficit sum after
Proposition~\ref{prop:criterion}, the decimal values in and
after~\eqref{eq:cutoff}, the summand bounds for $s=1/10$ in
Section~\ref{sec:cone}, the numerical minima printed in
Appendix~\ref{sec:cert}, the paragraph on Liu's three-dimensional
bound and Oler's inequality in Section~2.5 and the historical remarks.
The source files
are at \mbox{\url{https://github.com/wrenaquila7-sys/hadwiger-wills-lean}}.

\section{A unit slab and two splitting arguments}\label{sec:split}
\subsection{The functional}
Write $B^d$ for the Euclidean unit ball, with $\kappa_0=1$. We use
Steiner's normalization
\[
 \vol_d(K+tB^d)=\sum_{j=0}^d\kappa_{d-j} t^{d-j}V_j(K),\qquad t\ge0.
\]
In particular $2V_{d-1}$ is surface area for full-dimensional bodies.
Hadwiger's integral representation \cite[p.~214, (1.2)]{H75} is
\begin{equation}\label{eq:gaussian}
 \W(K)=\int_{\R^d}e^{-\pi\dist(x,K)^2}\,dx .
\end{equation}
Indeed integrate the Steiner polynomial against $2\pi t e^{-\pi t^2}\dt$
as in \cite[p.~214, (1.4)]{H75}.
See also Alonso-Guti\'errez, Hern\'andez Cifre and Yepes Nicol\'as
\cite[(1.4) and Theorem~A]{AHY}.

Formula \eqref{eq:gaussian} gives continuity under Hausdorff convergence
by domination using a common enclosing ball. It gives strict monotonicity
under proper inclusion, since the integrands differ strictly in a
neighbourhood of any point of the larger body outside the smaller.
Squared distances add on orthogonal products, so $\W$ multiplies. A
point factor leaves it unchanged, and for a box of side lengths $l_i$,
\begin{equation}\label{eq:product}
             \W(\rho Q)=\prod_i(1+\rho l_i)
                       =\sum_{j=0}^d\rho^j V_j(Q).
\end{equation}
We use the standard monotonicity and continuity of the $V_j$ under
inclusion and Hausdorff limits, for instance by the Kubota projection
formula \cite{Sch}.

If $E\cup F$ is convex then
\begin{equation}\label{eq:valuation}
  \W(E\cup F)+\W(E\cap F)=\W(E)+\W(F).
\end{equation}
In fact the segment joining nearest points of $E$ and $F$ to $x$ is
covered by the two closed sets, so meets their intersection. Every
point on it is at distance at most the larger of the two distances
from $x$. Thus the intersection gives the maximum distance and the
union gives the minimum. Comparing powers after dilation in
\eqref{eq:valuation} gives the valuation identity for each $V_j$ as well.

\subsection{Reduction to a slab}
For horizontal bodies $A,B\subset\R^m$ write
\[
 H(A,B)=\conv\big((A\times\{0\})\cup(B\times\{1\})\big),\qquad
 \Delta(A,B)=\W(H(A,B))-\W(A)-\W(B).
\]
The next lemma is the main step. We prove it in
Sections~\ref{sec:identity}--\ref{sec:hand} and Appendix~\ref{sec:cert}.

\begin{lemma}[Unit slab]\label{lem:slab}
For $0\le m\le22$ one has $\Delta(A,B)\ge0$, with equality exactly
when $A=B$.
\end{lemma}

\begin{proof}[Proof of the positive part of Theorem~\ref{thm:h} from the lemma]
If $a\in E$ and $b\in F$ realize the distance, first variation along
segments in $E$ and $F$ gives
\[
  (x-a)\cdot(b-a)\le0\le(y-b)\cdot(b-a)
                   \qquad(x\in E,\ y\in F).
\]
Thus the required height coordinate exists. Use any such coordinate
and any body $K$ containing $E\cup F$. Denote its parts at heights
$t\le0$, $0\le t\le1$, $t\ge1$ by $K_-,K_*,K_+$, respectively, and
its sections at $0,1$ by $A,B$, identified with horizontal bodies.
Valuation gives
\begin{align}
 \W(K)-\W(E)-\W(F)
  &=\big(\W(K_-)-\W(E)\big)+\big(\W(K_+)-\W(F)\big)\notag\\
  &\quad+\big(\W(K_*)-\W(H(A,B))\big)+\Delta(A,B).
 \label{eq:decompose}
\end{align}
All four terms are nonnegative. They vanish together exactly under
the three geometric conditions of the theorem, by strict monotonicity
and Lemma~\ref{lem:slab}. Take $K=\conv(E\cup F)$.
\end{proof}

\subsection{Splitting the lattice points}
\begin{proof}[Proof of Corollary~\ref{cor:w}]
If $G(K)=0$ the inequality is strict since $\W(K)\ge1$. Otherwise,
take the hull of the lattice points. Whenever it contains two distinct
lattice points, split the points at a half-integer in a coordinate
in which they differ, with a point on each side. Take the two new
hulls. They have a projection gap of at least one, so by
Theorem~\ref{thm:h} the sum of their functionals is at most the
parent's functional. The process ends in singletons, giving
\[
 G(K)\le \W\big(\conv(K\cap\Z^d)\big)\le\W(K).
\]

At equality $K$ is its lattice hull and every coordinate has integral
extrema. Every choice of first split gives the same two outer bounds,
so equality is necessary for \emph{every} such split. Fix a coordinate
of positive width. Each half-integer between its extrema may be
chosen first. Theorem~\ref{thm:h} forces a right prism between the
two adjacent integer levels, even if the original split had a wider
gap. Consecutive prisms have the same common section. Hence changing
this coordinate to any value in its range preserves membership in $K$.
Doing this one coordinate at a time gives the entire integral box.
The converse follows from \eqref{eq:product}.
\end{proof}

Wills allowed bounded convex sets \cite[p.~57]{W73}. Passing to the
closure can only increase the count. Equality requires every vertex
of the resulting integral box to belong to the original set, which
then contains their convex hull.

We record the consequences for radii, mean width and diameter
considered by Wills \cite[p.~59, after Satz~2]{W73},
\cite[p.~510]{W78}. Bokowski \cite[pp.~93--95]{Bok} proved the
parallel body bound and its consequences below for $2\le d\le5$.
Corollary~\ref{cor:w} extends this family to $6\le d\le23$.
Set $\rho_d=\kappa_d^{-1/d}$. For $d\le23$,
\[
      G(K)\le\vol_d(K+\rho_d B^d)
             \le\kappa_d(R+\rho_d)^d,\qquad
      G(K)\le\vol_d(K)(1+\rho_d/r)^d\quad(r>0),
\]
where $R,r$ are the circumradius and inradius. As Hadwiger observed
\cite[p.~220, (3.2)]{H75}, $\W(K)\le\vol_d(K+\rho_d B^d)$ in every
dimension. Indeed log convexity of $\Gamma$ gives
$\kappa_i\ge\kappa_d^{i/d}$ for $0\le i\le d$, so the Steiner
coefficients at radius $\rho_d$ are all at least one. For the
last two estimates enclose $K$ in a ball, or put its inball at the
origin and use $K+\rho_d B^d\subseteq(1+\rho_d/r)K$.

For the mean width $\bar w$ and diameter $D$ this gives
\[
 G(K)\le \left(1+\kappa_d^{1/d}\bar w/2\right)^d
       \le \left(1+\kappa_d^{1/d}D/2\right)^d .
\]
Indeed Urysohn's inequality bounds the volume of the parallel body
by that of a ball of the same mean width $\bar w+2\rho_d$.

\subsection{Splitting the centres}
\begin{proof}[Proof of Theorem~\ref{thm:cuts}]
Scale lengths to make the diameter one. Choose a ball in each cell.
At each node of the binary tree of cuts take the hull of all descendant
centres. They lie at least $1/2$ inside every ancestral cutting
half-space, so the two child hulls have a unit projection gap.
Induction from the leaves gives $N\le\W(K)$ for the root hull $K$,
whatever the initial convex container. Now take $Q$ to be a box.
Then $K$ lies in the inner box $\prod_i[1/2,L_i-1/2]$, whose
functional is $\prod_i L_i$ by \eqref{eq:product}.

At equality the root hull fills the inner box, and equality holds at
every node. Whenever a node hull is a box, apply Theorem~\ref{thm:h}
with the two planes at distance $1/2$ from the cut. The slab of the
box is a right prism along the unit normal $e$ of the cut. In particular
$e$ vanishes in the coordinates of zero width. If $e_i e_j\ne0$ for
two distinct indices, intersect the middle section with a line through
one of its points in direction $e_j\mathbf e_i-e_i\mathbf e_j$, where
$\mathbf e_i$ are coordinate unit vectors. At an endpoint of this
intersection the point is still in the box and one of those two
coordinates is at its bound. It cannot move both ways along $e$,
contrary to the prism property.

Thus each cut is axial. The child hulls are boxes, keeping all but one
interval and replacing that interval $[a,b]$ by $[a,c]$ and $[c+1,b]$.
Starting at singleton leaves, induction shows that every node hull
has integral side lengths and that its centres fill the step-one grid
from its lower corner. This gives the stated grid at the root, including
zero lengths of the inner box. Successive coordinate cuts into unit
cubes realize the grid.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:density}]
Use unit diameter. In a finite totally separable family, separate
any two balls by a hyperplane missing all interiors and recurse in
both subfamilies until each contains one ball. The same induction on
centre hulls gives $N\le\W(K)$. If there is an enclosing box, cutting
the current cell at each separation gives the successive cuts required
by Theorem~\ref{thm:cuts}, including at equality.

For disks with a two-dimensional hull the bound on $N$ is the
convex polygon case of the Oler inequality of Bezdek and L\'angi
\cite[Theorem~1]{BL20}, since $\W(K)$ is area plus half the
perimeter plus one.

For the $N_R$ balls meeting the observation ball $RB^d$, the
centres lie in $(R+1/2)B^d$. Consequently
\[
        N_R\le\W((R+1/2)B^d)=\kappa_d R^d+O_d(R^{d-1}).
\]
The volume covered inside the observation ball is at most
$N_R\kappa_d/2^d$. Divide this volume by $\kappa_d R^d$ and take
the upper limit as $R\to\infty$. Balls centred on $\Z^d$ have density
$\kappa_d/2^d$ and are totally separable by half-integer coordinate
planes.
\end{proof}

\subsection{The convex hull of the balls}
For $3\le d\le23$ we recover the sausage inequality in Conjecture~3
of Bezdek and L\'angi \cite[p.~21]{BL}. Stolzenberg's preprint
\cite[Theorem~1.1]{St} gives this inequality and its equality case
for arbitrary packings in $d\ge5$. For totally separable
packings in $3\le d\le41$, the Lean project of wispiANt \cite{Lean}
gives the inequality. Its argument also splits the centres along a
separating hyperplane and takes the two child hulls. It estimates the
volume gained after adding a ball.

For a totally separable packing of $N>1$ balls of diameter one,
write $K$ for the hull of their centres. The hull of the balls is
$K+\half B^d$. Put $q_i=\kappa_i/2^i$. Then $q_0=q_1=1$ and
$q_i<q_{i-1}$ for $i\ge2$, by slicing a ball of diameter one.
Steiner's formula and Corollary~\ref{cor:density} give
\[
 \vol_d(K+\half B^d)
   =q_d+\sum_{j=1}^d q_{d-j}V_j(K)
   \ge q_d+q_{d-1}\big(\W(K)-1\big)
   \ge q_d+(N-1)q_{d-1}.
\]
For $d\ge3$, $q_{d-2}>q_{d-1}$, so equality forces $V_2(K)=0$
and hence collinear centres.
Their span has length at least $N-1$, with equality exactly when
consecutive centres are one unit apart. So equality holds exactly when
the centres are collinear and consecutive centres are one unit apart.
In dimensions three and four the proof is computer-free.

In dimension three Zihan Liu \cite[Theorem~B, (1.2)]{Liu} proposes a
computer-assisted proof of a strong sausage bound for arbitrary
packings. At radius $1/2$ Liu's
alternative says that the hull volume is at least
$L_N=\pi/6+(N-1)\pi/4$ or is strictly greater than $N/\sqrt2$.
This implies the bound $L_N$ for $N\le3$. For $N\ge4$ we have
$N/\sqrt2<L_N$, so the alternative alone gives neither the bound
nor uniqueness for totally separable packings of that size.
For coplanar centres the computation of \cite[\S7]{Liu},
applied at radius $1/2$, reduces the bound to Oler's inequality,
which applies since $1/2<\sqrt3/\pi$. After division by
$\pi/4$ the coefficient of area is $4/\pi$, strictly above Oler's
$2/\sqrt3$ \cite{Ol}, so equality requires collinearity.

\section{An exact section formula and the obstruction}\label{sec:identity}
The sections of $H(A,B)$ are the Minkowski interpolants
$C_t=(1-t)A+tB$. Hadwiger's section inequality
\cite[p.~218, (2.4)]{H75}, also \cite[Theorem~A(ii)]{AHY}, gives
\[
 \W(H(A,B))\ge\half\big(\W(A)+\W(B)\big)+\int_0^1\W(C_t)\dt .
\]
For unequal sections the integral can be too small to supply the
other half of the endpoint sum. We calculate exactly what the
inequality discards. It depends on the speed of each supporting plane.

\subsection{Horizontal normal coordinates}
Take $m\ge2$ and first assume that the support functions of $A,B$
are smooth with positive curvature radii. For $\theta\in S^{m-1}$ write
\[
 h_t(\theta)=\max_{x\in C_t} x\cdot\theta=h_A(\theta)+tp(\theta),
 \qquad p=h_B-h_A,\qquad R_t=\nabla^2 h_t+h_t I.
\]
Derivatives on the sphere are covariant. The eigenvalues of $R_t$ are
the principal radii, and $e_j(R)$ denotes their $j$th elementary
symmetric function, with $e_0=1$. Let $d\sigma$ be spherical area and put
\[
 I_k=\int_0^\infty r^{k-1}e^{-\pi r^2}\,dr=\frac1{k\kappa_k},
 \qquad \alpha_k=\frac{k\kappa_k}{\kappa_{k-1}}\quad(k\ge1).
\]
Set $\mu_0(t)=\vol_m(C_t)$ and define measures on the sphere by
\begin{equation}\label{eq:measures}
 d\mu_k(t,\theta)= I_k e_{m-k}(R_t(\theta))\,d\sigma(\theta)
                      \qquad(1\le k\le m).
\end{equation}
In particular $\mu_m$ is uniform probability and is independent of $t$.
When a sum of integrals includes $k=0$ we use scalar multiplication
by $\mu_0(t)$.

The boundary point of normal $\theta$ is $X_t=h_t\theta+\nabla h_t$.
Its tangential differential is $R_t$, so $x=X_t+r\theta$, $r>0$,
parametrizes the exterior with Jacobian
$\det(R_t+rI)=\sum_{k=1}^m r^{k-1} e_{m-k}(R_t)$.
Integration in \eqref{eq:gaussian} gives
\[
 \W(C_t)=\mu_0(t)+\sum_{k=1}^m\int d\mu_k(t),\qquad
 \int d\mu_k(t)=V_{m-k}(C_t).
\]
The second identity follows by dilation and comparison of degrees.
When $m=1$, use the two endpoints of an interval with the two normals
in $S^0$, each of weight $I_1=1/2$. The same formulas hold.

\subsection{The cost of moving a supporting plane}
Put $H_0=1$. For $k\ge1$ and $s\ge0$ set
\begin{align}
 H_k(s)&=(1+s^2)^{-k/2}
          +ks\int_0^s (1+x^2)^{-1-k/2}\,dx, \label{eq:H}\\
 \lambda_k(s)&=H_k(s)-\alpha_k s/2
          =k\int_s^\infty(x-s)(1+x^2)^{-1-k/2}\,dx .\label{eq:lambda}
\end{align}
Indeed $H_k(0)=1$, $H'_k(0)=0$ and
\[
 H_k''(s)=k(1+s^2)^{-1-k/2},\qquad H'_k(\infty)=\alpha_k/2
\]
by the beta integral. In particular $0<\lambda_k\le1$.

\begin{lemma}\label{lem:identity}
For the hull of the two sections we have
\begin{equation}\label{eq:half}
 \W(H(A,B))-\half\big(\W(A)+\W(B)\big)
    = \int_0^1\sum_{k=0}^m\int H_k(|p|)\,d\mu_k(t)\dt .
\end{equation}
On an interval $[a,b]$ of arbitrary positive height, the same formula
uses integration from $a$ to $b$ and $p=(h_B-h_A)/(b-a)$.
\end{lemma}
\begin{proof}
Fix $x\in\R^m$, $y\in\R$ and consider
\[
   g(t)=\exp\big(-\pi(\dist(x,C_t)^2+(y-t)^2)\big).
\]
Its maximum is the integrand for the hull. Interpolating nearest
points at two heights and using convexity of the squared norm proves
that $\log g$ is concave. Also $g$ is Lipschitz, since
$d_H(C_t,C_v)\le |t-v|\|p\|_\infty$, where $d_H$ is Hausdorff
distance. A unimodal absolutely continuous function has total
variation equal to twice its maximum minus its two end values. Thus
\[
   \max g=\half\left(g(0)+g(1)+\int_0^1 |g'(t)|\dt\right).
\]

Extend support functions and $p$ by positive homogeneity. We have
\[
 \half\dist(x,C_t)^2
   =\max_{v\in\R^m}\big(x\cdot v-h_t(v)-\half |v|^2\big).
\]
For $q=\proj_{C_t}x$, replacing $h_t(v)$ by $q\cdot v$ gives the upper
bound $\half|x-q|^2$, attained uniquely at $v=x-q$ by the projection
inequality. This maximizer depends continuously on $t$. Evaluating
the difference quotients at the old and new maximizers therefore
gives derivative $-p(x-q)$ for half the squared distance. Writing
$x-q=r\theta$, with the slope term taken as zero at $r=0$, yields
\[
             g'(t)=2\pi g(t)\big(y-t+rp(\theta)\big).
\]
Integrating $|g'|/2$ in $y$ gives $e^{-\pi r^2}J(rp)$, where
\[
  J(b)=\pi\int_\R |z+b|e^{-\pi z^2}\,dz,\qquad
  J(0)=1,\quad J'(0)=0,\quad J''(b)=2\pi e^{-\pi b^2}.
\]
The average of $J(rs)$ against $r^{k-1}e^{-\pi r^2}\,dr/I_k$ is
$H_k(|s|)$. Indeed its second derivative is
\[
 \frac{2\pi}{I_k}\int_0^\infty r^{k+1} e^{-\pi(1+s^2)r^2}\,dr
    = k(1+s^2)^{-1-k/2}
\]
since $2\pi I_{k+2}=kI_k$, and the initial data agree. Gaussian
moments justify differentiation. Interior points contribute $\mu_0(t)$.
Tonelli's theorem and the normal coordinates give \eqref{eq:half}.
The argument uses actual height throughout, so applies on $[a,b]$.
\end{proof}

\subsection{A cone in dimension 24}\label{sec:cone}
\begin{proof}[Proof of the negative part of Theorem~\ref{thm:h}]
Take $A=\{0\}$ and $B=sB^m$, giving a cone with $p=s$. At $s=1$
this is Betke's example \cite[p.~208]{B77} with the ends interchanged.
The two ends at heights zero and one are at distance one. Expanding
$\kappa_m(ts+r)^m$ in $r$ gives
$V_j(C_t)=a_j(ts)^j$, where $a_j=\binom mj\kappa_m/\kappa_{m-j}$.
Add a small ball to both ends and pass to the limit to apply
\eqref{eq:half}. Integration of $t^j$ gives
\begin{equation}\label{eq:cone}
 \Delta(A,B)=\sum_{j=0}^m a_j s^j
 \left(\frac{H_{m-j}(s)}{j+1}-\frac{1+\mathbf1_{\{j=0\}}}{2}\right).
\end{equation}
The constant and linear terms vanish. The $j=0$ summand contributes
$m s^2/2$ at second order, and the $j=2$ summand contributes
$-a_2s^2/6=-\pi(m-1)s^2/6$. Thus the coefficient is exactly
\eqref{eq:cutoff}. It is negative for $m=23$, giving failure in
dimension 24 for small positive $s$. Embedding gives failure in all
higher dimensions. One can even increase the gap by $3\varepsilon$
and thicken both ends by $\varepsilon$ to get full-dimensional
examples at distance greater than one, by continuity.
\end{proof}

For an explicit example take $m=23$ and $s=1/10$. Twice integrating
the quadratic Taylor upper bound for $(1+x)^{-1-k/2}$ at $x=0$,
with $x$ the squared integration variable, gives
\[
 H_k(s)\le 1+\frac k2 s^2-\frac{k(k+2)}{24}s^4
                       +\frac{k(k+2)(k+4)}{240}s^6 .
\]
All summands of \eqref{eq:cone} from $j=2$ on are negative since
$H_k(s)\le1+ks^2/2\le1.115$. Use $a_0=1$, $a_1=1048576/88179$ and
$a_{j+2}/a_j=2\pi(22-j)/((j+1)(j+2))$, replacing $\pi$ by its lower
bound $3.14159$ in this recurrence. For $j=0,\ldots,7$ the resulting
upper bounds on the summands, rounded up in units of $10^{-6}$, are
\[
 112669,\quad 64129,\quad -91453,\quad -58955,\quad
 -20361,\quad -4972,\quad -941,\quad -144 .
\]
Their sum is $-28$ in these units, already enough for strict failure.

For comparison, the first dimensions in which \eqref{eq:cone} is
negative for the fixed radii $1$, $1/2$ and $1/10$ are respectively
$42$, $29$ and $24$ (Appendix~\ref{sec:radii}). Thus shrinking the
base brings the failure down to dimension 24. The sign argument at
$s=0$ and the explicit example above use no numerical search.

\section{From sections to scalar inequalities}\label{sec:scalar}
To obtain the second half of the endpoint sum in \eqref{eq:half},
we integrate one intrinsic volume at a time. Differentiating its
measure introduces the measure of the next lower degree. A monotonicity
condition on the multiplier gives a sign to the extra term containing
spherical derivatives.

\subsection{Variation of the measures}
On a linear interval the normal velocity of $X_t$ is $p$, so
\begin{equation}\label{eq:volume}
 \mu'_0(t)=\int p\det R_t\ds=\alpha_1\int p\,d\mu_1(t).
\end{equation}
For $m=1$ this just differentiates the length of an interval.

\begin{lemma}\label{lem:var}
For $1\le k<m$ and any locally Lipschitz nondecreasing
$\phi\colon\R\to\R$,
\begin{equation}\label{eq:var}
 \int \phi(p)\,\partial_t d\mu_k(t)
       \le \alpha_{k+1}\int p\phi(p)\,d\mu_{k+1}(t).
\end{equation}
\end{lemma}
\begin{proof}
Put $j=m-k$ and $T=D e_j(R_t)$ with respect to the trace pairing.
Diagonalization shows that $T$ is positive semidefinite and
$\tr T=k e_{j-1}(R_t)$. Indeed each diagonal entry in a principal
frame is the elementary symmetric function of degree $j-1$ in the
other radii, so each monomial occurs $k$ times in the trace.

Also $T$ is divergence free. The tensor $R_t$ is Codazzi, that is,
$\nabla_a(R_t)_{cb}=\nabla_b(R_t)_{ca}$. This follows by taking
tangential parts of the commuting ambient derivatives of $X_t$.
Starting from $D e_1=I$, apply the recurrence
\[
              D e_j=e_{j-1}I-(D e_{j-1})R_t .
\]
In the divergence of the product the term differentiating $D e_{j-1}$
vanishes by induction. The other contracts to $\nabla e_{j-1}$ by
the Codazzi identity, proving the assertion.

Differentiate \eqref{eq:measures} and first take smooth $\phi$.
Integration by parts on the sphere gives
\begin{align*}
 \int\phi(p)\,\partial_t d\mu_k(t)
  &= I_k\int\phi(p)\big(\tr(T\nabla^2p)+p\tr T\big)\ds\\
  &= \alpha_{k+1}\int p\phi(p)\,d\mu_{k+1}(t)
        -I_k\int\phi'(p)\langle T\nabla p,\nabla p\rangle\ds ,
\end{align*}
where $kI_k/I_{k+1}=\alpha_{k+1}$. The subtracted integral is
nonnegative. Approximate $\phi$ on the bounded slope range by
smooth nondecreasing functions to obtain \eqref{eq:var}.
\end{proof}

\subsection{Multipliers for the endpoint sums}
Start with $f_0(u,s)=u$ on $[0,1]\times[0,\infty)$. We use locally
Lipschitz functions $f_k$ with values in $[0,1]$, nonincreasing in $s$
and independent of $s$ for all sufficiently large $s$. Require
\begin{equation}\label{eq:boundary}
 f_k(0,s)=0,\qquad f_k(1,s)=1,\qquad f_k(u,0)=u
\end{equation}
and, for each $s$ and almost every $u$,
\begin{equation}\label{eq:step}
   \partial_u f_k(u,s)\le \lambda_k(s)+\alpha_k s f_{k-1}(u,s)
                        \qquad (k\ge1).
\end{equation}
The height variable will run in opposite directions according to
the sign of the support slope. For $0\le t\le1$ set
\begin{equation}\label{eq:b}
 b_k(t,z)=
 \begin{cases}
      1/2-f_k(1-t,z),&z\ge0,\\
      f_k(t,-z)-1/2,&z<0 .
 \end{cases}
\end{equation}
The two branches agree at zero by \eqref{eq:boundary}, and $b_k$
is nondecreasing in $z$. It goes from $-1/2$ at $t=0$ to $1/2$
at $t=1$, with $b_0=t-1/2$. For either sign, \eqref{eq:step}
amounts to
\begin{equation}\label{eq:bder}
 \partial_t b_k(t,z)+\alpha_k z b_{k-1}(t,z)\le H_k(|z|).
\end{equation}

\begin{lemma}[Endpoint estimate]\label{lem:end}
Suppose \eqref{eq:boundary}--\eqref{eq:step} hold through index
$r<m$. For smooth sections as above,
\begin{align}
 \frac{T_r^m(A)+T_r^m(B)}2
 &\le \int_0^1\sum_{k=0}^r\int H_k(|p|)\,d\mu_k(t)\dt \notag\\
 &\qquad+\alpha_{r+1}\int_0^1\int p b_r(t,p)\,d\mu_{r+1}(t)\dt .
 \label{eq:end}
\end{align}
\end{lemma}
\begin{proof}
Differentiate $\sum_{k=0}^r\int b_k(t,p)\,d\mu_k(t)$, using the
scalar convention for $k=0$. The slope $p$ is fixed in $t$.
Apply \eqref{eq:volume} and \eqref{eq:var} to the measure derivatives.
At each index $1\le k\le r$ the term coming from the preceding
measure combines with $\partial_t b_k$ as in \eqref{eq:bder}.
The derivative of $b_0$ is one. Only the term involving
$d\mu_{r+1}$ remains unpaired. The multipliers have uniform
Lipschitz bounds on the compact slope range, so Fubini's theorem
justifies the almost everywhere differentiation and integration.
The two end values give the left side of \eqref{eq:end}.
\end{proof}

\subsection{The last index and equality}
For $m\ge1$ define
\begin{equation}\label{eq:M}
 M_m(s)=\lambda_m(s)+\alpha_m s\int_0^1 f_{m-1}(u,s)\du-1 .
\end{equation}

\begin{proposition}\label{prop:criterion}
Given the functions through index $m-1$, all horizontal bodies satisfy
\begin{equation}\label{eq:margin}
   \Delta(A,B)\ge\int_{S^{m-1}} M_m(|h_B-h_A|)\,d\mu_m.
\end{equation}
In particular the unit slab lemma follows in horizontal dimension
$m$ if $M_m(s)>0$ for $s>0$.
\end{proposition}
\begin{proof}
For smooth bodies take $r=m-1$ in \eqref{eq:end}. Its left side is
$(\W(A)+\W(B))/2-1$ because the omitted measure has mass one.
The measure $\mu_m$ is fixed, and at each direction, with $s=|p|$,
\[
       \int_0^1 p b_{m-1}(t,p)\dt
              =s\left(\half-\int_0^1 f_{m-1}(u,s)\du\right).
\]
Subtracting the estimate from \eqref{eq:half} proves \eqref{eq:margin}.

For arbitrary $A,B$, average their support functions with smooth
probability kernels on the rotation group supported near the identity,
then add small positive constants. These are support functions of
Minkowski averages enlarged by balls. They are smooth with positive
radii and converge uniformly to the original supports. In one
dimension just add small intervals. The hulls converge in Hausdorff
distance, and the right side of \eqref{eq:margin} converges by
continuity of $M_m$ and independence of $\mu_m$ from the bodies.
Now $M_m(0)=0$. Distinct support functions differ on a nonempty
open set of positive $\mu_m$-measure. For $A=B$, the product
$A\times[0,1]$ gives equality.
\end{proof}

The lower bound survives repeated splitting. For any tree of
half-integer splits used in Corollary~\ref{cor:w}, let $A_v,B_v$
be the sections of the parent hull at the two integer levels adjacent
to the split at an internal node $v$. Whenever the criterion holds
for $m=d-1$, summing \eqref{eq:decompose} and \eqref{eq:margin} gives
\[
  \W(K)-G(K)\ge
      \sum_v\int M_m(|h_{B_v}-h_{A_v}|)\,d\mu_m .
\]
The parent and child functionals telescope and each leaf has
functional one. This records a contribution to the deficit from
every pair of unequal sections in the range of the unit slab lemma.

\subsection{An estimate in dimension 24}\label{sec:near}
The first dimension of failure still admits a small additive error.
Set $\varepsilon=7/100007$. The functions through index 22 constructed
in Appendix~\ref{sec:cert} give $M_{23}(s)\ge-\varepsilon$ for all
$s\ge0$ by Appendix~\ref{sec:m23}. Since $\mu_{23}$ is a probability
measure, \eqref{eq:margin} and \eqref{eq:decompose} give
\[
 \W\big(\conv(E\cup F)\big)\ge\W(E)+\W(F)-\varepsilon
       \qquad(\dist(E,F)\ge1,\ E,F\subset\R^{24}).
\]
The cone with $s=423/5000$ has difference less than
$-6.77\cdot10^{-5}$ by Appendix~\ref{sec:radii}, so any uniform
additive error must exceed $6.77\cdot10^{-5}$.

A splitting tree with $n\ge1$ leaves has exactly $n-1$ joins. For a
lattice hull or a hull of centres as in Section~\ref{sec:split}, this
gives $\W(K)\ge n-(n-1)\varepsilon$. Since
$(1-\varepsilon)^{-1}=1.00007$ exactly, we obtain
\[
  G(K)-1\le 1.00007\big(\W(K)-1\big),\qquad
  N-1\le 1.00007\big(\W(K_{\rm c})-1\big),
\]
where $K$ is any body in $\R^{24}$ and $K_{\rm c}$ is the hull of
centres in diameter-one units. The first bound uses monotonicity
and also holds if $G(K)=0$. For either successive cuts or totally
separable packings in a box the second gives
\[
       N-1\le 1.00007\left(\frac{\vol_{24}(Q)}{(2R)^{24}}-1\right).
\]
Applying the centre bound in expanding observation balls as in
Corollary~\ref{cor:density} bounds the upper density of a totally
separable packing by $1.00007\,\kappa_{24}/2^{24}$.

\section{The computer-free range}\label{sec:hand}
For the first three indices \eqref{eq:H} gives
\[
 H_1(s)=\sqrt{1+s^2},\qquad H_2(s)=1+s\arctan s,\qquad
 H_3(s)=\frac{1+2s^2}{\sqrt{1+s^2}},
\]
and $\alpha_1=2$, $\alpha_2=\pi$, $\alpha_3=4$. Put $q=\min(s,1)$,
$w=u(1-u)$ and take
\begin{equation}\label{eq:manual}
      f_1=u-qw,\qquad
      f_2=\max\{0,u-(\pi/2)qw\}.
\end{equation}
They have the prescribed boundary values, range and monotonicity.
The first inequality \eqref{eq:step} follows from
$1+|s-q|\le H_1(s)$. For the second, where the maximum in
\eqref{eq:manual} is zero, the derivative is zero almost everywhere
and the right side is nonnegative. For the other branch the required
bound, with $v=1-2u$, is
\[
   \frac\pi2(s-q)v+\frac\pi4 sq(1-v^2)\le s\arctan s .
\]
When $s\le1$ use $\arctan s\ge\pi s/4$ by concavity. When $s\ge1$
the maximum over $-1\le v\le1$ occurs at $v=1-1/s$. With $z=1/s$
the inequality becomes
\[
          \arctan z\le(\pi/4)(2z-z^2)\qquad(0\le z\le1).
\]
The difference of right and left sides vanishes at both ends.
Its derivative changes sign once, from positive to negative, since
$(1-z)(1+z^2)$ decreases from one to zero.

For $s>0$ we have $M_1=H_1-1>0$ and
$M_2=s\arctan s-(\pi/6)sq>0$. Integrating the unclipped expression
for $f_2$ gives
\[
            M_3(s)\ge H_3(s)-1-(\pi/3)sq .
\]
The ratio $(H_3(s)-1)/s$ increases by convexity, whereas
$(H_3(s)-1)/s^2=\int_0^1(1-t)H_3''(ts)\dt$ decreases. At $s=1$
both equal $3/\sqrt2-1>\pi/3$. This proves strict positivity on
both sides of one.

\begin{proof}[Completion of the proof of Lemma~\ref{lem:slab}]
The preceding computation and Proposition~\ref{prop:criterion}
give the lemma for $m=1,2,3$, and $m=0$ is immediate.
Appendix~\ref{sec:cert} constructs $f_1,\ldots,f_{22}$ satisfying
\eqref{eq:boundary}--\eqref{eq:step} and proves $M_{22}(s)>0$ for
$s>0$. Apply the proposition for $m=22$. Isometric embedding of the
horizontal space in $\R^{22}$ preserves $\Delta$ and the condition
$A=B$, giving all intermediate dimensions.
\end{proof}

\section{Keeping the leading terms in every dimension}\label{sec:projection}
The coefficient $c_m$ precludes using the last-index argument in
arbitrary dimension. We stop instead at $r<m$ in \eqref{eq:end}.
The remaining term can be bounded by an intrinsic volume of a single
projection, even when there are many integer sections.

\subsection{Section identities by degree}
Let $m=d-1\ge1$ and let $P$ project off the last coordinate.
Write $C_t=\{x\in\R^m:(x,t)\in K\}$, with nonempty sections for
$a\le t\le b$. First take $a<b$ and assume that $K$ is a convex
stack, meaning that the sections interpolate Minkowski linearly
between successive heights of a finite partition of $[a,b]$.
Suppose the knot sections have smooth support functions and positive
radii. On each open interval write $p=\partial_t h_t$, which can
change from interval to interval.

\begin{proposition}\label{prop:graded}
For such a stack and $0\le k\le m$,
\begin{equation}\label{eq:stack}
 V_{d-k}(K)=\frac{V_{d-k}(C_a)+V_{d-k}(C_b)}2
         +\int_a^b\int H_k(|p|)\,d\mu_k(t)\dt .
\end{equation}
For $1\le k\le m$ the corresponding projection identity is
\begin{equation}\label{eq:flat}
 V_{d-k}(PK)=\frac{V_{d-k}(C_a)+V_{d-k}(C_b)}2
          +\frac{\alpha_k}2\int_a^b\int |p|\,d\mu_k(t)\dt .
\end{equation}
For an arbitrary body $K$ and $1\le j\le d$ we have
\begin{equation}\label{eq:simple}
  0\le V_j(K)-V_j(PK)\le\int_a^b V_{j-1}(C_t)\dt .
\end{equation}
\end{proposition}

\begin{proof}
Sum \eqref{eq:half} over the intervals at their actual heights.
The two halves at an internal knot cancel the whole section
subtracted in \eqref{eq:valuation}. Under dilation by $\rho>0$ the
support slopes stay fixed, the measures scale by $\rho^{m-k}$ and
the height element by $\rho$. Comparing powers gives \eqref{eq:stack}.
The constant term is already accounted for by the end sections.

Compress the height by a factor $\varepsilon>0$. The stack tends
to $PK$ in a horizontal plane. In the integral for $k\ge1$,
\[
 \varepsilon H_k(|p|/\varepsilon)=
       \alpha_k|p|/2+\varepsilon\lambda_k(|p|/\varepsilon),
\]
and the last term lies between zero and $\varepsilon$. This proves
\eqref{eq:flat}. Subtracting the two formulas leaves the integral
of $\lambda_k$ against a measure of mass $V_{m-k}(C_t)$ at each
height, proving \eqref{eq:simple}. For $j=d$ use Cavalieri's formula.

For general knot sections use the same horizontal rotation average
and the same added ball at every knot, as in
Proposition~\ref{prop:criterion}. A section family is convex as a
stack exactly when its supports are concave in height in every
direction. Common smoothing preserves this condition, including
at the knots. The inequalities thus pass to arbitrary convex stacks
by continuity and bounded convergence.

For a general body, interpolate its sections on nested partitions
of mesh tending to zero, always including the two ends. These
inscribed convex stacks converge to $K$. Indeed, the supports of the
sections are concave in height, hence continuous at each interior
height, and uniformly Lipschitz in direction by boundedness of $K$.
The interpolated sections therefore converge in Hausdorff distance
at each interior height and agree at the endpoints. This also proves
convergence of the stacks by compactness. A common enclosing ball
bounds the integrands in \eqref{eq:simple}, giving the limit.
For a body of zero height the projection is an isometry.
\end{proof}

For the right inequality of \eqref{eq:compare}, iterate the lower
bound of \eqref{eq:simple} to get $\vol_j(P_I K)\le V_j(K)$ for
$|I|=j$. For the left inequality use induction on dimension in
\[
        V_j(K)\le V_j(PK)+\int_a^b V_{j-1}(C_t)\dt .
\]
The projection sums bounding the first term count the coordinate
sets omitting the last axis. The integrals of the projection sums
for the sections count those containing it by Fubini, since projecting
while keeping height commutes with sectioning. The cases $j=0$,
$j=d$ and $d=1$ are immediate.

\subsection{Summing over integer sections}
Ehrhart \cite[Theorems~3--5 and p.~144, remark~2]{E} already used
integer sections in dimensions two and three and discussed iteration
in higher dimensions. For polytopes with integer vertex heights,
Henriksson \cite[Lemmas~4.2--4.3]{Hen} uses Minkowski interpolation
and the lateral facet factor $H_1(|p|)=\sqrt{1+p^2}$. For a
full-dimensional lattice polytope $K$ in $d\ge3$, adding Henriksson's
estimates \cite[(5.2)--(5.3)]{Hen} gives the $r=1$ section bound
below with remainder $(\Lambda_d+2)V_{d-2}(K)$, where $\Lambda_d$
is the constant in \cite[Theorem~4.5]{Hen}. Our remainder at $r=1$ is
$V_{d-2}(PK)$. V\'azquez Velasco \cite[(5), (7)]{V203} proves the
analogous section estimate with diagonal projection terms in place
of the codimension-one intrinsic volumes and uses the same fibre
estimate \eqref{eq:fub} below.

Fix $0\le r\le22$, using \eqref{eq:manual} for $r\le2$ and the
appendix for larger $r$. Only $f_0$ is needed at $r=0$. We assume
$d\ge r+2$ and write $j=m-r\ge1$. The following estimate retains
enough of the difference between its two sides to settle equality
after passage to nonsmooth bodies.

\begin{lemma}\label{lem:sweep}
For every body $K\subset\R^d$,
\begin{equation}\label{eq:sweep}
 \sum_{i\in\Z,\ C_i\ne\varnothing} T_r^m(C_i)
            \le T_r^d(K)+V_j(PK).
\end{equation}
If $X$ is the stack interpolating the nonempty integer sections
from the first to the last, at heights $a_0<b_0$, then
\begin{align}
 T_r^d(X)+V_j(PX)-\sum_{i=a_0}^{b_0} T_r^m(C_i)
 \ \ge\ \eta^j\left(V_j(PX)-
               \frac{V_j(C_{a_0})+V_j(C_{b_0})}2\right)
 \label{eq:strict}
\end{align}
for some $\eta>0$ depending only on the chosen $f_r$.
\end{lemma}

\begin{proof}
Without integer sections \eqref{eq:sweep} is immediate. For a
single section $C$, monotonicity bounds its terms of degrees
$m,\ldots,j+1$ by the same degrees in $T_r^d(K)$, and its last
term $V_j(C)$ by $V_j(PK)$. Otherwise convexity gives an integer
section at every intermediate integer. The interpolant $X$ is
convex by concavity of the section supports and lies in $K$. It
suffices to prove \eqref{eq:strict}, first for a horizontally
smoothed stack and then by continuity.

On each $[i,i+1]$ apply \eqref{eq:end} with local height $v=t-i$.
The last integrand satisfies
\[
  p b_r(v,p)=\half |p|-|p|f_r(u,|p|),\qquad
  u=\begin{cases}1-v,&p\ge0,\\ v,&p<0.\end{cases}
\]
For the moment drop the subtracted term. Add over the intervals,
then restore the missing halves of the first and last sections
on both sides. On the right, \eqref{eq:stack} for $k=0,\ldots,r$
uses the endpoint terms of degrees $m,\ldots,j+1$ since the
sections have $V_d=0$. Formula \eqref{eq:flat} for $k=r+1$ uses
exactly the remaining endpoint degree $j$. Thus we obtain
\eqref{eq:sweep} for $X$. The resetting of the multipliers at a knot
presents no difficulty because their endpoint values are independent
of the slope.

To recover the dropped term choose $0<\eta\le1/2$ such that
$f_r(u,s)\ge1/2$ for $1-\eta\le u\le1$ and every $s$. This follows
by compactness from continuity, the endpoint value and constancy for
large $s$. In each direction on a unit interval the density of
$\mu_{r+1}$ is proportional to $e_{j-1}(R_v)$ in local coordinates.
Since
\[
 R_{\eta v}=(1-\eta)R_0+\eta R_v\succeq\eta R_v ,
\]
monotonicity of the eigenvalues gives
\[
 \int_0^\eta e_{j-1}(R_v)\,dv
       \ge\eta^j\int_0^1 e_{j-1}(R_v)\,dv .
\]
This includes $e_0=1$. The same bound holds on the last fraction
$\eta$ by reversal. Use the first fraction for $p\ge0$ and the last
for $p<0$. The dropped contribution is therefore at least
$\eta^j(\alpha_{r+1}/2)\int_{a_0}^{b_0}\int |p|\,d\mu_{r+1}(t)\dt$.
By \eqref{eq:flat} this is the right side of \eqref{eq:strict}.
Both sides now involve only intrinsic volumes, so common smoothing
can be removed.
\end{proof}

\subsection{Induction and the equality cases}
\begin{proof}[Proof of Theorem~\ref{thm:p}]
Fix $r$ and induct on $d$. In dimensions $d\le r+1$ the result is
Corollary~\ref{cor:w}, since $A_0=V_0$. For $r\le2$ these starting
dimensions are covered by the hand proof. For $d\ge r+2$ keep
$j=m-r$ as above. For any $I\subseteq\{1,\ldots,m\}$,
\begin{equation}\label{eq:fub}
 \sum_{i\in\Z,\ C_i\ne\varnothing}\vol_{|I|}(P_I C_i)
 \le \vol_{|I|+1}(P_{I\cup\{d\}}K)+\vol_{|I|}(P_I K).
\end{equation}
Indeed, over each point of $P_I K$ the vertical fibre of
$P_{I\cup\{d\}}K$ is an interval. It contains at most one plus its
length in integers. Integration proves the claim. The empty set of
coordinates simply counts the integer heights.

Sum the induction bounds for the sections. Bound their leading terms
by \eqref{eq:sweep} and their remaining terms by \eqref{eq:fub} for
$|I|\le j-1$. This counts every coordinate set of size at most $j$
containing the last coordinate and every set of size at most $j-1$
omitting it. The missing sets are the horizontal sets of size $j$.
Their contribution $A_j(PK)$ dominates $V_j(PK)$ by
\eqref{eq:compare}, proving \eqref{eq:p}.

It remains to show that equality forces an integral box. We use
Henze's cell argument \cite[Lemmas~1.1 and~2.1]{Henze} also for
lower-dimensional bodies. Henze credits Betke and Wills for the
fundamental cell bound. Suppose first that $r=0$ or $\dim K\le j$.
In the first case $V_d=A_d$. In the second all terms of degrees
above $j$ vanish. In either case the right side of \eqref{eq:p} is
\begin{equation}\label{eq:cubes}
       \sum_{i=0}^d A_i(K)=\vol_d(K+[0,1]^d).
\end{equation}
Adding a unit coordinate segment increases volume by the volume of
the perpendicular projection, by integration along fibres. Iterating
in distinct coordinates gives \eqref{eq:cubes}. The enlarged body
contains the unit cubes based at $K\cap\Z^d$, with disjoint interiors.
Equality forces their finite closed union to fill it, since any missed
point would have a neighbourhood meeting this full-dimensional body
in positive volume. A convex union of finitely many such cubes is a
polytope. Each facet is covered by finitely many cube faces, so its
supporting hyperplane must coincide with one of their coordinate
planes at an integer offset. The union is therefore an integral box.
Subtracting the support function of $[0,1]^d$ shows that $K$ itself
is an integral box.

Now suppose $\dim K>j$, so $\dim PK\ge j$. Equality must hold for
every nonempty integer section in the induction hypothesis. Moreover
\eqref{eq:fub} for $I=\varnothing$ forces the two extreme heights
$a,b$ of $K$ to be integers. If $a=b$ apply induction to this sole
section. Otherwise equality throughout \eqref{eq:sweep} forces
$V_j(PX)=V_j(PK)$ and equality in the estimate for the interpolant
$X$. By \eqref{eq:strict},
\[
            V_j(C_a)=V_j(C_b)=V_j(PK)>0.
\]

For clarity, $V_j$ decreases strictly on passage to a proper compact
convex subset of a body of dimension at least $j$. Choose a direction
strictly separating a missed point from the smaller body. Its
component in the direction space of the larger body is nonzero.
Complete it to a $j$-plane on which the larger body projects with
full rank, for example by using $j-1$ directions in that space
perpendicular to the chosen direction. The projected volumes
differ strictly there and on a neighbourhood of that plane. The
Kubota formula gives strictness. Consequently $C_a=C_b=PK$.
Convexity now gives $K=PK\times[a,b]$, with $PK=C_a$ an integral box
by induction. Conversely \eqref{eq:product} and $A_i(Q)=V_i(Q)$
give equality for every integral box $Q$.
\end{proof}

The induction uses the inequalities \eqref{eq:step} only through
index $r$. In particular at $r=22$ and $d=24$ the last term in
\eqref{eq:sweep} is $V_1(PK)$. This needs no $f_{23}$.

\appendix
\section{The scalar construction through index 22}\label{sec:cert}
We construct functions with the properties of
Section~\ref{sec:scalar} through $k=22$, and prove $M_{22}(s)>0$
for $s>0$. The slab estimate uses $f_0,\ldots,f_{21}$ and the strict
integral test. The projection estimate uses $f_{22}$ as well.
One further integral of $f_{22}$ gives the dimension-24 estimate.
All computer calculations are confined to this appendix.
The accompanying script requires Python 3.8 or later and its
standard library. From the source directory run
\begin{center}
\texttt{python3 -I -B anc/verify.py}
\end{center}
The construction is polynomial near $s=0$. Elsewhere we use
piecewise quadratics in $u$, with coefficients linear between
successive slope values. The derivative of a quadratic is affine,
so two inequalities per interval in $u$ suffice.

\subsection{The origin}
Put $\delta=1/80$, $w=u(1-u)$ and $v=1-2u$. For $0\le s\le\delta$
and $1\le k\le22$ set
\begin{equation}\label{eq:small}
 f_k=u+w\left[-\frac{\alpha_k}{2}s+
       \frac{\pi(k-1)}6 s^2 v+
       \frac{\alpha_k\pi(k-2)_+}{12}s^3 w\right],
\end{equation}
where $x_+=\max(x,0)$. The identities
\[
 \alpha_1=2,\quad \alpha_2=\pi,\quad
 \alpha_k=\frac{k-1}{k-2}\alpha_{k-2}\ (k\ge3),\qquad
 \alpha_k\alpha_{k-1}=2\pi(k-1)\ (k\ge2)
\]
give $2\le\alpha_k<12$ for $1\le k\le22$. The bracket in
\eqref{eq:small} has absolute value at most
$6\delta+(7\pi/2)\delta^2+5\pi\delta^3<1$, so $0\le f_k\le1$.
Its $s$-derivative is negative since the positive contributions
are at most $7\pi\delta+15\pi\delta^2<1$. The boundary values follow
directly.

Twice integrating $H_k''(s)\ge k(1-(1+k/2)s^2)$ gives
\[
 \lambda_k(s)\ge
     1-\frac{\alpha_k s}2+\frac k2s^2-\frac{k(k+2)}{24}s^4 .
\]
The identities $w'=v$, $(wv)'=1-6w$ and $(w^2)'=2wv$ give
\begin{equation}\label{eq:smallgap}
 \lambda_k+\alpha_k s f_{k-1}-\partial_u f_k
 \ \ge\ s^2\left(c_k-\frac{k(k+2)}{24}s^2\right),
\end{equation}
with precisely the coefficient $c_k$ of \eqref{eq:cutoff}. Indeed the
linear terms cancel. For $k\ge2$ the product identity for the
$\alpha_k$ cancels the term in $s^2w$ and the cubic coefficients
cancel the term in $s^3wv$. The fourth-order contribution from
$f_{k-1}$ is nonnegative. For $k=1$ substitute $f_0=u$ directly.
The bracket in \eqref{eq:smallgap} is at least
\begin{equation}\label{eq:reserve}
  11-\frac{7\pi}2-22\delta^2
      >\frac1{1200}>\frac{22}{8\cdot80^2}.
\end{equation}
Integrating the $k=22$ inequality proves strict positivity of
$M_{22}$ for $0<s\le\delta$. At $\delta$ both tests still hold
if each $\lambda_k$ is reduced by $k(\delta/80)^2/8$.

\subsection{Slope knots and lower bounds}
Use the integers
\[
      J=80,\qquad N=512,\qquad D=2^{42},\qquad Q=2ND=2^{52}.
\]
For $0\le i\le8J$ take
\[
       h_i=\delta\,2^{\lfloor i/J\rfloor}/J,\qquad
       s_i=h_i\big(J+(i\bmod J)\big).
\]
Thus $s_0=\delta$, $s_{8J}=16/5$ and $s_{i+1}-s_i=h_i$, including
the change from one group of $J$ intervals to the next. In particular
$h_{i-1}\le h_i$. At each $i\ge1$ and $1\le k\le23$ use integers
$L,A$ depending on $(i,k)$ with
\begin{equation}\label{eq:data}
 0\le\frac LD\le\lambda_k(s_i)-
 \frac{k h_i^2}{8(1+s_{i-1}^2)^{1+\lfloor k/2\rfloor}},
 \qquad 0<\frac AD\le\alpha_k s_i .
\end{equation}
In the last column use $L=0$ after verifying that the upper bound
is nonnegative. The deduction in \eqref{eq:data} is for interpolation
in $s$.

\subsection{A quadratic on each height interval}
In one column, an integer row $F=(F_0,\ldots,F_{2N})$ represents
$f_k(u,s_i)$ as follows. On $j/N\le u\le(j+1)/N$ set $t=Nu-j$
and $\ell=2j$. In the quadratic Bernstein basis the value is
\begin{equation}\label{eq:quad}
 \frac{(1-t)^2 F_\ell+2t(1-t)F_{\ell+1}+t^2 F_{\ell+2}}Q .
\end{equation}
Neighbouring intervals share an endpoint. The odd entries are the
middle Bernstein coefficients. At index $k=0$
take $F_\ell=\ell D$ for every $\ell$, representing $u$.

Within column $i$ process $k=1,\ldots,22$ in order. Write $G$ for
the completed row at $k-1$ in this column and $U$ for the row at
$k$ in column $i-1$, with the convention below when $i=1$.
Start at $F_0=0$. For $j=0,\ldots,N-1$ put $\ell=2j$ and set
\begin{align}
 x&=G_\ell,\qquad y=\min\{G_{\ell+2},\,2G_{\ell+1}-G_\ell\},
                                                        \notag\\
 F_{\ell+1}&=\min\{U_{\ell+1},\,F_\ell+L+\lfloor Ax/Q\rfloor\},
                                                        \label{eq:update}\\
 F_{\ell+2}&=\min\{U_{\ell+2},\,F_{\ell+1}+L+\lfloor Ay/Q\rfloor\}.
                                                        \notag
\end{align}
The finite tests require $0=F_0\le F_1\le\cdots\le F_{2N}=Q$.
Hence each quadratic is nondecreasing and takes values in $[0,1]$.

Here is why \eqref{eq:update} suffices on the whole interval. The
line with endpoint values $x/Q,y/Q$ lies below the preceding
quadratic $f_{k-1}$. Its three coefficients in the same basis are
$x,(x+y)/2,y$ in units of $1/Q$, each bounded above by the matching
entry of $G$. Meanwhile the derivative of \eqref{eq:quad} in $u$ is
\[
 \frac{(1-t)(F_{\ell+1}-F_\ell)+t(F_{\ell+2}-F_{\ell+1})}{D}.
\]
Thus it is bounded by $L/D+(A/D)f_{k-1}(u,s_i)$ as required.
Coefficientwise comparison with $U$ also bounds the whole quadratic
from above by the one represented by $U$.

For $k=22$ calculate
\[
 S=\sum_{j=0}^{N-1}(G_{2j}+G_{2j+1}+G_{2j+2}).
\]
The integral of $f_{21}$ is $S/(3NQ)$ since the three Bernstein
basis functions each have integral $1/3$ on $[0,1]$. Require
\begin{equation}\label{eq:top}
                 A S-(D-L)3NQ>0.
\end{equation}
This proves the strict test \eqref{eq:M} at $s_i$, even with the
deduction in \eqref{eq:data}.

\subsection{The first column}
At $i=1$ we need a cap below the polynomial \eqref{eq:small} at
$s=\delta$. Write its bracket as $a+bu+cw$ and let $\bar a,\bar b,
\bar c$ be integer lower bounds for $Qa,Qb,Qc$. For $j=0,\ldots,N$
put $z=j(N-j)$ and take
\[
 U_{2j}=2jD+\left\lfloor
        \frac{z(\bar a N^2+\bar b jN+\bar c z)}{N^4}
                  \right\rfloor .
\]
This rounds down at the endpoints of each interval since all basis
multipliers are nonnegative. In between take
\[
 U_{2j+1}=\left\lfloor\frac{U_{2j}+U_{2j+2}}2\right\rfloor
                  -\left\lceil\frac{4Q\delta}{N^2}\right\rceil
             \qquad(0\le j<N).
\]
Indeed
\[
 \big|\partial_{uu} f_k(u,\delta)\big|
       \le 12\delta+21\pi\delta^2+40\pi\delta^3<16\delta
\]
by differentiating \eqref{eq:small}. At fractional position $t$ the
chord can exceed the polynomial by at most
$8\delta t(1-t)/N^2$. The middle coefficient has weight $2t(1-t)$,
so the displayed deduction covers this error even on the two
intervals touching $0$ and $1$.

\subsection{Interpolation and extension in the slope}
Interpolate the functions linearly in $s$ at fixed $u$, starting with
\eqref{eq:small} at $s_0$. The caps enforce monotonicity in $s$.
Consequently $s f_{k-1}(u,s)$ is concave on each interpolation
interval, as its second derivative is twice a nonpositive slope.
The chord of $\lambda_k$ on $[s_i,s_{i+1}]$ exceeds that function
by at most
\[
 B_i=\frac{k h_i^2}{8(1+s_i^2)^{1+k/2}}
\]
by the bound on $\lambda_k''=H_k''$. Both endpoint deductions
dominate $B_i$. At the left this follows from
$(1+s_i^2)^{-1-k/2}\le(1+s_{i-1}^2)^{-1-\lfloor k/2\rfloor}$
for $i\ge1$, and from \eqref{eq:reserve} for $i=0$. At the right
use $h_{i+1}\ge h_i$ and the smaller exponent in \eqref{eq:data}.
Linear interpolation of the inequalities now proves
\eqref{eq:step} and strict positivity in \eqref{eq:M} for $m=22$
between knots. Beyond $16/5$ keep the functions fixed. The last
column already uses $L=0$, while $\lambda_k>0$ and the products
$s f_{k-1}$ can only increase there. The resulting functions are
locally Lipschitz, including at the joins.

\subsection{Exact arithmetic and margins}
For completeness the following specifies all rounding in the script.
Integration by parts in \eqref{eq:lambda} gives
\begin{align*}
 \lambda_1(s)&=\sqrt{1+s^2}-s,\qquad
 \lambda_2(s)=1-s\arctan(1/s),\\
 (k-2)\lambda_k(s)&=(k-1)\lambda_{k-2}(s)
                       -(1+s^2)^{-(k-2)/2}\qquad(k\ge3).
\end{align*}
For $|x|\le1/2$ the alternating partial sums of $\arctan x$ with
50 and 51 terms enclose its value. Use
$\pi/4=\arctan(1/2)+\arctan(1/3)$ and the three expressions
\[
 \arctan(1/s)=
 \begin{cases}
  \pi/2-\arctan s,& 0<s\le1/2,\\
  \pi/4+\arctan((1-s)/(1+s)),&1/2<s\le2,\\
  \arctan(1/s),&s>2
 \end{cases}
\]
to obtain rational bounds. For $R=1+s^2$ use the consecutive
multiples of $2^{-100}$ bracketing $\sqrt R$, obtained by integer
square root. Use the lower root in $\lambda_1$ and the upper angle
in $\lambda_2$. Propagate lower bounds by the recurrence, using
the upper root divided by $R^{(k-1)/2}$ for the subtracted power
at odd $k$, and the exact power at even $k$.

The recurrence for $\alpha_k$ propagates both bounds on $\pi$.
Put $P_k=1+ks^2/2-k(k+2)s^4/24$. The Taylor estimates at the
origin and in Section~\ref{sec:cone} give lower and upper bounds on
$\lambda_k$. At every positive grid column the script tests the
computed lower approximation $\widehat\lambda_k$ against both,
allowing $2^{-80}$ for downward rounding on the lower side,
\[
 P_k-\alpha_k^+s/2-2^{-80}\le\widehat\lambda_k
 \le P_k-\alpha_k^-s/2+\frac{k(k+2)(k+4)}{240}s^6 ,
\]
where $\alpha_k^-,\alpha_k^+$ enclose $\alpha_k$. The one-sided
recurrence supplies the certified lower bound independently of this
test. In \eqref{eq:data} scale the lower bounds by $D$ and round
down, including the exact deduction before rounding. The script
also checks both defining floor inequalities. For the first cap,
with $b_*=\pi(k-1)\delta^2/6$, the bracket coefficients are
\[
 a=-\alpha_k\delta/2+b_*,\qquad b=-2b_*,\qquad
 c=\alpha_k\pi(k-2)_+\delta^3/12 .
\]
Use upper bounds in negative terms and lower bounds in positive
terms, then scale by $Q$ and round down. All subsequent floors,
including those of negative numbers, are literal integer floors.

The $640$ columns give $14\,080$ rows and $640$ strict tests
\eqref{eq:top}. The smallest excess of the second candidate in the
last line of \eqref{eq:update} over $Q$ at the final endpoint,
divided by $Q$, is $287788970/2^{52}$ at $(i,k)=(1,1)$.
The smallest value of the left side of \eqref{eq:top} divided by
$3NQD$ is
\[
    \frac{30147612124156721822230358}{3\cdot2^{103}}
           >9.90\cdot10^{-7},
\]
at $i=1$. This is a margin at the positive grid columns. At the
origin $M_{22}(0)=0$, and \eqref{eq:smallgap} supplies strictness
for arbitrarily small positive slopes.

\subsection{The integral at index 23}\label{sec:m23}
To bound $M_{23}$ use $f_{22}$ in \eqref{eq:M}. On $[0,\delta]$,
integrate \eqref{eq:small} using $\int_0^1 w\du=1/6$ and
$\int_0^1 wv\du=0$. Dropping the nonnegative cubic term and using
the lower Taylor bound for $\lambda_{23}$ gives
\[
 M_{23}(s)\ge s^2\left(c_{23}-\frac{23\cdot25}{24}s^2\right).
\]
This decreasing lower bound at $\delta$, even after subtracting
$23(\delta/J)^2/8$ for the first interpolation interval, exceeds
$-4\cdot10^{-6}$.

In each of the 640 columns take $L,A$ from \eqref{eq:data} at
$k=23$ and $S$ from the row for $f_{22}$ as in \eqref{eq:top}.
The minimum over these columns is
\[
 \min_i\frac{AS-(D-L)3NQ}{3NQD}
   =-\frac{2127809245956587635267490204}{3\cdot2^{103}}
   >-\frac7{100007},
\]
attained at $i=216$, $s_i=17/200$. These are lower bounds on
$M_{23}(s_i)$ with the interpolation deduction already made.
The concavity of $s f_{22}$ on each interval and the same chord
estimate for $\lambda_{23}$ carry the lower bound to all intermediate
slopes. The last column uses $L=0$, so the bound persists beyond
$16/5$. This proves the estimate in Section~\ref{sec:near} without
constructing a row at index 23.

\subsection{Fixed cone radii}\label{sec:radii}
For the comparisons in Sections~\ref{sec:cone} and~\ref{sec:near}
we evaluate \eqref{eq:cone} by rational intervals. Put
$b_k=(1+s^2)^{-k/2}$ and $U_k=\int_0^s(1+x^2)^{-1-k/2}\,dx$.
Then $U_0=\arctan s$, $U_1=s b_1$ and, by integrating the
derivative of $x(1+x^2)^{-k/2}$,
\[
 kU_k=s b_k+(k-1)U_{k-2}\quad(k\ge2),\qquad H_k=b_k+ksU_k .
\]
Use $a_0=1$, $a_1=\alpha_m$ and
$a_{j+2}/a_j=2\pi(m-j-1)/((j+1)(j+2))$.
Enclose $\pi$ and $b_1$ between consecutive multiples of $2^{-80}$
using the preceding arctangent bounds and integer square root.
For $U_0$ use $\pi/4$ at $s=1$ and the alternating sums otherwise.
Compute the two nonnegative sums in \eqref{eq:cone} separately,
with all inputs at their lower endpoints and then at their upper
endpoints. Subtract opposite endpoints to enclose the difference.

For $s=1,1/2,1/10$ the script tests every dimension from two to
$42,29,24$, respectively. Only the last difference in each list
is negative and all preceding ones are positive. At $d=24$ and
$s=423/5000$ it also gives
$-7/100007<\Delta<-677/10^7$.

\end{document}